\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[a4paper,margin=26mm,top=25mm,bottom=26mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype,booktabs,enumitem,float}
\floatstyle{ruled}
\newfloat{algorithm}{htbp}{loa}
\floatname{algorithm}{Algorithm}
\usepackage{xcolor}
\definecolor{linkblue}{RGB}{19,66,106}
\usepackage[colorlinks=true,allcolors=linkblue,bookmarksnumbered=true,
  pdftitle={A (3/2 - epsilon)-approximation for the windy postman problem},
  pdfauthor={Xiaoxiao Yang},
  pdfkeywords={windy postman problem, approximation algorithms, odd cuts, T-joins}]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\LP}{\operatorname{LP}_{\mathrm{odd}}}
\newcommand{\OPT}{\operatorname{OPT}}
\newcommand{\odd}{\operatorname{odd}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\Prob}{\mathbb{P}}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\eps}{\varepsilon}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\ratio}{\frac{20923}{14011}}
\newcommand{\doi}[2]{\href{https://doi.org/#1}{#2}}
\newcommand{\floor}[1]{\lfloor #1\rfloor}
\newcommand{\ceil}[1]{\lceil #1\rceil}
\newlist{pseudocode}{enumerate}{1}
\setlist[pseudocode]{label=\footnotesize\arabic*,leftmargin=2.1em,
  labelsep=.85em,topsep=3pt,itemsep=1pt,parsep=0pt}
\newcommand{\State}[1][0]{\item\hspace*{#1\algindent}}
\newlength{\algindent}
\DeclareMathOperator*{\argmin}{arg\,min}
\newcommand{\Tour}{\mathop{\mathrm{Tour}}\nolimits}
\newcommand{\Round}{\mathop{\mathrm{Round}}\nolimits}
\newcommand{\suppG}{\mathcal{G}}
\title{\bfseries\LARGE A \(\boldsymbol{(3/2-\eps)}\)-approximation for the\\[2pt]
  windy postman problem}
\author{Xiaoxiao Yang\thanks{School of Mathematics and Statistics, Yunnan University,
Kunming 650504, China. \href{mailto:yx698896@163.com}{\texttt{yx698896@163.com}}}}
\date{}

\begin{document}
\maketitle
\vspace{-1.4em}
\begin{abstract}
The windy postman problem asks for a minimum-cost closed walk
traversing every edge of a connected undirected multigraph.
Each edge has a nonnegative rational cost in each direction.
We give a deterministic polynomial-time algorithm with approximation
ratio \(20923/14011=3/2-187/28022\), improving the \(3/2\) guarantee
of Raghavachari and Veerasamy. The bound holds relative to the
odd-cut relaxation and thus also bounds its integrality gap.
An edge whose net flow rounds to zero must be traversed in both
directions. We use a packing of \(T\)-joins to construct eleven even
subgraphs. Each such edge with unit total traversal in the relaxation
belongs to at least ten of them. Perturbing the circulation along
Eulerian orientations of these subgraphs yields a saving when two
simpler bounds are nearly tight.
\end{abstract}

\noindent\textbf{Keywords.}
Windy postman problem, approximation algorithms, odd cuts, \(T\)-joins.

\section{Introduction}\label{sec:intro}

In the undirected Chinese postman problem, it suffices to decide which
edges to duplicate. Adding a minimum-cost join on the odd-degree
vertices makes the graph Eulerian, and every Euler tour of the
augmented graph is optimal~\cite{EJ}. When traversal costs depend on
direction, the choice of an orientation affects the cost. Even an
Eulerian graph may admit a postman tour cheaper than every Euler tour.

The \emph{windy postman problem} (WPP)~\cite{Minieka} is defined on a
finite connected undirected multigraph \(G=(V,E)\) with \(V\ne\varnothing\). Each edge has a
nonnegative rational cost in each direction. A \emph{postman tour}
\(W\) is a closed walk that traverses every edge at least once. Its
cost \(w(W)\) is the sum of the costs of its traversals in their
respective directions. We write \(\OPT(G,w)\) for the minimum tour cost.

The WPP is NP-hard by a reduction from the mixed postman
problem~\cite{Guan}. A polynomial-time algorithm for Eulerian graphs
leads to a \(2\)-approximation for general graphs~\cite{Win}.
The ratio was improved to \(3/2\) in~\cite{RVwindy}, where the WPP
is called the \emph{asymmetric postman problem}. A separate
\(3/2\)-approximation is known for the mixed postman problem~\cite{RVmixed}.

We measure the cost of our tours against the optimum value
\(\LP(G,w)\) of the odd-cut relaxation~\cite{GW}. The improvement
below is uniform over all instances, regardless of the asymmetry
of the costs.

\begin{theorem}\label{thm:main}
There is a deterministic polynomial-time algorithm that, on every
instance of the windy postman problem, returns a tour \(W\) satisfying
\[
  w(W)\le \ratio\,\LP(G,w)\le \ratio\,\OPT(G,w),
  \qquad
  \ratio=\frac32-\frac{187}{28022}.
\]
\end{theorem}

The relaxation combines flow balance and edge coverage with the
odd-cut inequalities used in a cutting-plane algorithm for the
WPP~\cite{GW}. Our bound on the integrality gap does not require
the additional facet-defining inequalities studied in~\cite{COPRS}. The reduction in~\cite{Guan} transfers the approximation
guarantee to the mixed postman problem.

To see the obstacle to rounding, fix a reference direction for each
edge. Its \emph{net flow} is the difference between the forward and
reverse traversal counts. These differences form an integral circulation in any tour.
An edge can have zero net flow, a possibility excluded in the
minimum-cost nowhere-zero flow problem~\cite{CLR}. A tour with zero
net flow on an edge must traverse it in each direction, although the
relaxation can cover it with half a unit in each direction.

Let \(L=\LP(G,w)\). We express the net flow of an optimal LP
solution as a convex combination of integral circulations and construct
a tour from each. Using the coefficients as probabilities, write \(2A\)
for the expected cost of traversing the edges rounded to zero in
both directions. The cheapest tour costs at most \(L+A\). To obtain
a complementary bound, we augment the graph by a minimum-weight join and
solve the resulting Eulerian instance. Comparing its optimum with
a fractional solution with twice the original net flow gives a bound
of \(2L-A\). The two bounds meet at \(A=L/2\).

To improve the bound when \(A\) is close to \(L/2\), we construct
a third tour.
If the edges rounded to zero form an even subgraph, choosing the
cheaper direction of an Euler tour in each component saves at least
half the cost of traversing these edges in both directions. In general,
correcting the parity of this subgraph may affect edges already covered.

We use the odd-cut inequalities and a packing theorem~\cite{DS} to
construct eleven even subgraphs. Consider an edge covered by exactly
one unit in the relaxation. If its net flow rounds to zero, the edge
belongs to at least ten of these subgraphs. If its net flow rounds
to one, it belongs to at most one. This difference lets us perturb
the circulation along Eulerian orientations of the subgraphs. We
bound the saving by averaging over the \(2^{11}\) ways to reverse
these orientations and find the best choice by enumeration.
Appendix~\ref{app:choice} explains the choice of eleven joins.

\section{The odd-cut relaxation and circulation rounding}\label{sec:lp}

An edgeless graph admits a tour of cost zero. Each loop contributes
the same amount to the LP and tour optima, namely its cheaper
directional cost. We remove loops and insert each once in its cheaper
direction when constructing the tour. If all edges are loops, we
traverse them at their common vertex. Henceforth \(G\) is loopless,
\(m=|E|\ge1\), and parallel edges are distinct.

For a multiset \(F\) of edges, let \(\odd(F)\) be the set of
odd-degree vertices of \((V,F)\), and write \(a(F)=\sum_{e\in F}a_e\),
counting multiplicities. For \(S\subseteq V\) of even cardinality,
an \emph{\(S\)-join} is an edge set \(J\) with \(\odd(J)=S\).
The cut \(\delta(X)\) consists of the edges with exactly one endpoint
in \(X\). It is an \emph{\(S\)-cut} if \(|X\cap S|\) is odd.
Set \(T=\odd(E)\). Summing degrees over \(X\) gives
\[
                |\delta(X)|\equiv |X\cap T|\pmod 2 .
\]

Let \(B\) be the node--arc incidence matrix of a reference orientation
of \(G\). Write \(w_e^+,w_e^-\) for the costs in the reference and
reverse directions, \(x_e^+,x_e^-\) for their traversal counts, and
\(t_e\) for the excess over one traversal. The odd-cut relaxation
\(P_2(G)\) of Gr\"otschel and Win~\cite{GW} has optimum value
\begin{equation}\label{eq:lp}
\begin{aligned}
 L=\min\quad &\sum_{e\in E}(w_e^+x_e^+ + w_e^-x_e^-)\\
 \text{s.t.}\quad & B(x^+-x^-)=0,\\
 &x_e^++x_e^-=1+t_e &&(e\in E),\\
 &t(\delta(X))\ge 1 &&(X\subseteq V,\ |X\cap T|\text{ odd}),\\
 &x_e^+,x_e^-,t_e\ge0 &&(e\in E).
\end{aligned}
\end{equation}
A tour crosses every cut an even number of times. Since a \(T\)-cut
contains an odd number of edges, at least one of them must be
traversed more than once. This proves \(L\le\OPT(G,w)\). There are
no \(T\)-cut constraints when \(T=\varnothing\).
Otherwise, a minimum \(T\)-cut with capacities \(t\) identifies a
violated inequality or certifies that all \(T\)-cut inequalities
hold~\cite{PR}.

Fix an optimal solution of~\eqref{eq:lp}. Reverse the reference
direction of each edge with \(x_e^+<x_e^-\), interchanging its costs
and variables and negating its column of \(B\). The net flow
\(f=x^+-x^-\) now satisfies \(f\ge0\) and \(Bf=0\). A reference
direction need not be cheaper than its reverse.

Write \(s_+=\max\{s,0\}\). For each \(e\in E\), define
\[
 c_e=\tfrac12(w_e^++w_e^-),\quad b_e=\tfrac12(w_e^+-w_e^-),\quad
 u_e=(1-f_e)_+,\quad d_e=1-u_e=\min\{1,f_e\}.
\]
A fractional solution with net flow \(f_e\) needs at least
\(\max\{1,f_e\}=f_e+u_e\) traversals of \(e\). Thus
\[
 q_e=1+t_e-f_e-u_e\ge0,\qquad q_e=t_e\quad\text{if }f_e\le1 .
\]
The edge contributes \(b_ef_e+c_e(1+t_e)=w_e^+f_e+c_e(u_e+q_e)\)
to the objective. Define
\begin{equation}\label{eq:ahq}
  A=\sum_e c_eu_e,\qquad H=\sum_e c_eu_ed_e,\qquad
  Q=\sum_e c_eq_e .
\end{equation}
Summing the edge costs and using \(d_e=1-u_e\), we obtain
\begin{equation}\label{eq:cost}
            L=\sum_e w_e^+f_e+A+Q,\qquad
            \sum_e c_eu_e^2=A-H .
\end{equation}
Only edges with \(0<f_e<1\) contribute to \(H\). The term \(Q\)
measures the cost of traversal beyond what net flow and coverage require.

To recover a tour from an integral circulation \(z\in\Z^E\), traverse
each edge with \(z_e\ne0\) exactly \(|z_e|\) times in the direction
given by its sign. Traverse every edge with \(z_e=0\) once in each
direction. Since \(Bz=0\) and the underlying graph is connected, the
resulting directed multigraph has an Euler tour, denoted by
\(\Tour(z)\). Its cost is \(\Phi(z)\), where linear interpolation
between consecutive integers gives
\begin{equation}\label{eq:phi}
 \Phi_e(s)=b_es+c_e\bigl(|s|+2(1-|s|)_+\bigr),
 \qquad \Phi(y)=\sum_e\Phi_e(y_e).
\end{equation}
In particular, \(\Phi_e(0)=2c_e\) and
\(\Phi_e(s)=w_e^+s+2c_e(1-s)_+\) for \(s\ge0\).
The function \(\Phi_e\) need not be convex, but it is affine on
every unit interval with integral endpoints.

\begin{lemma}\label{lem:round}
For a rational circulation \(y\), let
\[
 P(y)=\{z\in\R^E:Bz=0,\ \floor{y}\le z\le\ceil{y}\}.
\]
In polynomial time one can find an integral minimizer of \(\Phi\)
over \(P(y)\) and express \(y\) as a convex combination of at most
\(m+1\) integral circulations in \(P(y)\).
\end{lemma}
\begin{proof}
The incidence matrix is totally unimodular~\cite{Schrijver}, so every
vertex of \(P(y)\) is integral. Since \(\Phi\) is affine on \(P(y)\),
a minimum-cost circulation computation yields an integral minimizer.
For the decomposition, express the current point as a convex
combination of a vertex of its minimal face and a point on a proper
subface. Each step reduces the dimension until a vertex is reached.
Appendix~\ref{app:box} gives the construction and the encoding-length
bound.
\end{proof}

Denote an integral minimizer in Lemma~\ref{lem:round} by \(\Round(y)\).
Since \(y\in P(y)\), the tour \(\Tour(\Round(y))\) costs at most
\(\Phi(y)\).

\section{Two complementary bounds on the tour cost}\label{sec:second}

Apply Lemma~\ref{lem:round} to \(f\). Let \(\suppG\) be the support
of the decomposition and regard its coefficients as probabilities.
Thus a random \(g\in\suppG\) satisfies \(\E_g g=f\). If \(f_e<1\),
then \(g_e\in\{0,1\}\), whereas \(f_e\ge1\) implies \(g_e\ge1\).
It follows that
\begin{equation}\label{eq:marginals}
           \Prob_g(g_e=0)=u_e,\qquad \Prob_g(g_e>0)=d_e .
\end{equation}
Let \(W_1\) be a cheapest tour among \(\Tour(g)\) for \(g\in\suppG\),
and write \(C_1=w(W_1)\). The expected cost on edges with \(g_e=0\)
is \(2\sum_e c_eu_e=2A\). On all other edges the cost is linear in
\(g_e\). Hence, by~\eqref{eq:cost} and~\eqref{eq:phi},
\begin{equation}\label{eq:c1}
 C_1\le\E_g\Phi(g)=\sum_e w_e^+f_e+2A=L+A-Q .
\end{equation}

To obtain a bound with the opposite coefficient of \(A\), we
increase the traversal requirement on each edge of a \(T\)-join.
The cost of the augmented instance will determine the join weights.

For \(r\in\Z_{\ge1}^E\), call the requirements \(r\) \emph{Eulerian}
if the multigraph with \(r_e\) copies of each \(e\) has only even
degrees. We allow additional traversals beyond these requirements.
Consider the linear program
\begin{equation}\label{eq:aug}
\begin{aligned}
 C(r)=\min\quad &\sum_e(w_e^+y_e^+ + w_e^-y_e^-)\\
 \text{s.t.}\quad &B(y^+-y^-)=0,\qquad y^++y^-\ge r,\qquad
                       y^+,y^-\ge0 .
\end{aligned}
\end{equation}
We use the following integrality property of the Eulerian case~\cite{Win}.

\begin{lemma}\label{lem:aug}
If \(r\) is Eulerian, an integral optimum of~\eqref{eq:aug} can be
found in polynomial time.
\end{lemma}
\begin{proof}
Fix the net flow \(z=y^+-y^-\). The minimum feasible total on edge
\(e\) is \(\max\{r_e,|z_e|\}\). Since \(c_e\ge0\), this total
minimizes the cost on \(e\), giving
\[
                  b_ez_e+c_e\max\{r_e,|z_e|\}.
\]
Take an optimal \(z\) and set \(v=(z-r)/2\).
Then \(Bv=-Br/2\) is integral because each entry of \(Br\) has the
parity of the corresponding degree in the required multigraph.
As a function of \(v_e\), the displayed cost has possible breakpoints
only at \(-r_e\) and \(0\). Its sum over the edges is therefore affine
on the box \(\floor v\le v'\le\ceil v\). Total unimodularity gives
an integral minimizer \(v'\) in this box subject to \(Bv'=-Br/2\).

Now \(z'=r+2v'\) is a circulation with \(z'_e\equiv r_e\pmod 2\).
Writing \(s'_e=\max\{r_e,|z'_e|\}\), we obtain nonnegative integral
traversal counts \((s'_e\pm z'_e)/2\) of optimal cost. Both
optimizations are linear programs of polynomial size.
\end{proof}

For any \(T\)-join \(J\), let \(j=\ind_J\) denote its incidence
vector and let \(\ind\) denote the all-ones vector. Then \(r=\ind+j\)
is Eulerian. To bound \(C(r)\), take net flow \(2f\) and total
\(s_e=\max\{1+j_e,2f_e\}\). Since \(Bf=0\), the counts
\(y_e^\pm=(s_e\pm2f_e)/2\) are feasible for~\eqref{eq:aug}.
The cost on \(e\) is
\[
                  2w_e^+f_e+c_e(1+j_e-2f_e)_+ .
\]
For \(e\notin J\), we have \((1-2f_e)_+\le u_e^2\).
For \(e\in J\), the corresponding term is \((2-2f_e)_+=2u_e\).
The difference between these two bounds suggests the weights
\begin{equation}\label{eq:ell}
           \ell_e=c_e(2u_e-u_e^2)=c_e(1-d_e^2).
\end{equation}
Indeed, summing the two cases gives
\begin{equation}\label{eq:compare}
       C(\ind+j)\le 2\sum_e w_e^+f_e+\sum_e c_eu_e^2+\ell(J).
\end{equation}

Choose a minimum-weight \(T\)-join \(J\) under \(\ell\), taking
\(J=\varnothing\) if \(T=\varnothing\). By~\eqref{eq:lp}, \(t\)
is nonnegative and has value at least one on every \(T\)-cut.
By the Edmonds--Johnson description of the \(T\)-join
dominant~\cite{EJ},
\begin{equation}\label{eq:join}
             \ell(J)\le\sum_e\ell_e t_e\le Q .
\end{equation}
The second inequality uses \(\ell_e\le c_e\) and the fact that
\(\ell_e>0\) implies \(f_e<1\), hence \(t_e=q_e\).
For the polyhedral description and the polynomial-time algorithm,
see also~\cite[Theorems~2.19 and~1.29]{TV}. In this join computation
alone, one may retain a cheapest edge under \(\ell\) in each parallel
class and assign it the sum of the \(t\)-values in that class.
This preserves every cut value and can only decrease the fractional
cost. The original coverage requirements remain in force on all edges.

Let \(W_2\) be an Euler tour of the integral solution given by
Lemma~\ref{lem:aug} for \(r=\ind+j\). By~\eqref{eq:cost},
\eqref{eq:compare} and~\eqref{eq:join}, its cost \(C_2=w(W_2)\)
satisfies
\begin{equation}\label{eq:c2}
  C_2=C(\ind+j)\le 2(L-A-Q)+A-H+Q=2L-A-H-Q .
\end{equation}
Averaging~\eqref{eq:c1} and~\eqref{eq:c2} yields
\begin{equation}\label{eq:half}
              \min\{C_1,C_2\}\le \tfrac32 L-\tfrac12 H-Q .
\end{equation}
For both tours to cost \(3L/2\), we must have \(H=Q=0\) and \(A=L/2\).
By~\eqref{eq:ahq}, every edge contributing to \(A\) then has
\(d_e=0\) and
\(q_e=0\), hence \(f_e=t_e=0\). This suggests changing the net flow
on these edges while limiting the cost of the change elsewhere.

\section{A third tour from a packing of joins}\label{sec:third}

Fix \(g\in\suppG\), and let
\[
         U=\{e\in E:g_e=0\},\qquad D=E\setminus U,\qquad T_g=\odd(U).
\]
For any \(T_g\)-join \(J'\), the symmetric difference
\(U\triangle J'\) is even. Orienting it along Euler tours gives
a circulation supported on \(U\setminus J'\) and \(J'\cap D\).
We want to change the net flow on many edges of \(U\) but on few
edges with \(g_e=1\). To this end we construct several \(T_g\)-joins
and bound how many use each edge. The difficulty is that the
relaxation controls \(T\)-cuts, whereas \(T_g\) may differ from \(T\).

\subsection{The auxiliary multigraph}\label{sec:packing}

We use the following case of a packing theorem of DeVos and Seymour.
Appendix~\ref{app:pack} gives a polynomial-time construction.

\begin{theorem}[DeVos and Seymour {\cite[Theorem~1.1]{DS}}]\label{thm:packing}
Let \(S\) be the set of odd-degree vertices of an undirected
multigraph \(M\), and let \(k\ge1\) be an integer. If every \(S\)-cut
of \(M\) has at least \(2k\) edges, then \(M\) contains \(k\) pairwise
edge-disjoint \(S\)-joins.
\end{theorem}

We apply the theorem with \(k=11\). Form a multigraph \(M_g\) on
\(V\) by replacing every edge \(e\) with \(m_e\) distinct copies, where
\begin{equation}\label{eq:copies}
 m_e=
 \begin{cases}
  \min\{23,\,1+2\floor{21t_e}\}, &g_e\in\{0,1\},\\
  22, &g_e\ge2\text{ and }g_e\text{ is even},\\
  23, &g_e\ge3\text{ and }g_e\text{ is odd}.
 \end{cases}
\end{equation}
For \(g_e\le1\), the multiplicity before truncation is odd and lies in
\((21t_e,1+42t_e]\). The lower bound will certify the cut condition, and
the upper bound will limit the number of joins using \(e\).

\begin{lemma}\label{lem:copies}
The odd-degree vertices of \(M_g\) are precisely \(T_g\), and
every \(T_g\)-cut of \(M_g\) has at least \(22\) edges.
\end{lemma}
\begin{proof}
By~\eqref{eq:copies}, \(m_e\equiv g_e+\ind_U(e)\pmod 2\).
The multiplicities \(g_e\) give even degree at each vertex because
\(g\) is an integral circulation. Thus \(\odd(E(M_g))=\odd(U)=T_g\).

Fix \(X\subseteq V\) with \(|X\cap T_g|\) odd. If some edge in
\(\delta_G(X)\) has at least \(22\) copies, the bound follows.
Otherwise \(g_e\in\{0,1\}\) on the cut. The number of crossing
edges with \(g_e=1\) is even, since \(g\) sends equal integral
amounts into and out of \(X\). The number with \(g_e=0\) is odd
because \(|X\cap T_g|\) is odd. Thus \(\delta_G(X)\) is a \(T\)-cut
and \(t(\delta_G(X))\ge1\).

No crossing edge has its multiplicity truncated. Using
\(1+2\floor a>a\) for \(a\ge0\), we obtain
\[
 |\delta_{M_g}(X)|=\sum_{e\in\delta_G(X)}m_e
              >21\,t(\delta_G(X))\ge21 .
\]
Thus \(|\delta_{M_g}(X)|\ge22\).
\end{proof}

By Theorem~\ref{thm:packing} and Lemma~\ref{lem:copies}, we can find
eleven pairwise edge-disjoint \(T_g\)-joins
\(\widehat J_1,\ldots,\widehat J_{11}\) in \(M_g\). Project each
\(\widehat J_i\) to a set \(J_i\subseteq E\) by retaining \(e\) if
\(\widehat J_i\) contains an odd number of copies of \(e\).
This projection preserves degree parity. The \(J_i\) are therefore
\(T_g\)-joins in \(G\). They may share original edges, but
edge-disjointness in \(M_g\) gives
\begin{equation}\label{eq:ne}
 n_e:=|\{i:e\in J_i\}|\le\min\{11,m_e\}.
\end{equation}
In particular, \(n_e\le1+42t_e\) whenever \(g_e\le1\).

Orient each nontrivial component of \(F_i=U\triangle J_i\) along
an Euler tour. Let \(z^i\in\{-1,0,1\}^E\) have entry \(+1\) or
\(-1\) on \(F_i\) according to whether the orientation agrees with
the reference direction, and zero elsewhere. Then \(Bz^i=0\) and
\begin{equation}\label{eq:support}
 \sum_{i=1}^{11}|z^i_e|=
 \begin{cases}
      11-n_e,&e\in U,\\
      n_e,&e\in D .
 \end{cases}
\end{equation}
If \(T_g=\varnothing\), we take all joins empty. In this case each
\(F_i\) equals \(U\), and we still orient its nontrivial components.

\subsection{Perturbing the circulation}\label{sec:perturb}

By~\eqref{eq:copies}, \eqref{eq:ne} and~\eqref{eq:support}, when
\(t_e=0\), an edge with \(g_e=0\) appears in at least ten
of the \(F_i\), while an edge with \(g_e=1\) appears in at most one.
We exploit this difference by choosing whether to reverse each
orientation. For a sign vector \(\sigma\in\{-1,1\}^{11}\), set
\begin{equation}\label{eq:h}
  Z=\sum_{i=1}^{11}\sigma_i z^i,\qquad
  h=\frac{12g+42f+Z}{53}.
\end{equation}
Each sign acts on an entire orientation, so \(h=h(g,\sigma)\)
is a circulation for every \(g\) and \(\sigma\).
The coefficient \(12\) keeps \(h_e>0\) whenever \(g_e\ge1\), even
if all eleven orientations oppose the reference direction. The
coefficient \(42\) matches the bound \(n_e\le1+42t_e\) for \(g_e=1\),
and the denominator \(53=42+11\) ensures \(|h_e|\le1\) on \(U\).

Fix the joins and orientations for each \(g\). Let \(h^\star\)
minimize \(\Phi(h(g,\sigma))\) over all
\(g\in\suppG\) and all sign vectors. Our third tour is
\(W_3=\Tour(\Round(h^\star))\), of cost \(C_3=w(W_3)\).
To bound this minimum, choose \(g\) according to the decomposition
and then choose the signs independently and uniformly. Writing
\[
 \alpha=\frac{42}{53},\qquad \beta=\frac{1}{53},\qquad
 h=(1+\beta-\alpha)g+\alpha f+\beta Z,
\]
we have \(\E_{\sigma} Z=0\) for each \(g\), and consequently
\begin{equation}\label{eq:mean}
                     \E_{g,\sigma}h=(1+\beta)f .
\end{equation}
To separate the linear part of the cost, write
\begin{equation}\label{eq:psi}
 \Phi_e(s)=w_e^+s+c_e\psi(s),\qquad
 \psi(s)=|s|+2(1-|s|)_+-s .
\end{equation}
For \(|s|\le1\), we have \(\psi(s)=2-|s|-s\). Thus on \(U\)
we need a lower bound on \(\E_{\sigma}|h_e|\). This bound depends on how many of the \(F_i\) contain \(e\).

\begin{lemma}\label{lem:signs}
Let \(S_r\) be the sum of \(r\) independent uniform signs, with
\(S_0=0\), and let \(\kappa=\E|S_{10}|=315/128\).
Then \(\E|S_r|\ge r\kappa/10\) for \(0\le r\le11\).
\end{lemma}
\begin{proof}
Conditioning on \(S_r\) gives
\(\E|S_{r+1}|-\E|S_r|=\Prob(S_r=0)\).
Since \(\Prob(S_{2j}=0)=4^{-j}\binom{2j}{j}\) and
\(\Prob(S_{2j+1}=0)=0\), induction yields
\[
 \E|S_{2j}|=2j\,4^{-j}\binom{2j}{j},\qquad
 \E|S_{2j+1}|=(2j+1)\,4^{-j}\binom{2j}{j}.
\]
The ratio of successive terms of \(4^{-j}\binom{2j}{j}\) is
\((2j+1)/(2j+2)<1\). Hence the minimum of \(\E|S_r|/r\) for
\(1\le r\le11\) is attained at \(r=10,11\) and equals \(\kappa/10\).
\end{proof}

\begin{proposition}\label{prop:third}
With \(\omega=(1+\kappa)\beta=443/6784\), the third tour satisfies
\begin{equation}\label{eq:c3}
 C_3\le (1+\beta)L+(1-\omega)A+\alpha H+(2\alpha-1-\beta)Q .
\end{equation}
\end{proposition}
\begin{proof}
Fix \(g\) and first consider \(e\in U\). Then \(f_e<1\),
\(q_e=t_e\), and \(|h_e|\le(42f_e+11)/53\le1\).
By~\eqref{eq:support}, \(Z_e\) has the distribution of
\(S_{11-n_e}\). For any \(a,y\in\R\),
\((|a+y|+|a-y|)/2\ge|y|\). Symmetry of \(Z_e\) and
Lemma~\ref{lem:signs} therefore give
\begin{align*}
 \E_{\sigma}|h_e|
  &=\E_{\sigma}|\alpha f_e+\beta Z_e|
    \ge\beta\,\E_{\sigma}|Z_e|\\
  &\ge \frac{\beta\kappa}{10}(11-n_e)
    \ge\beta\kappa-\frac{\alpha\kappa}{10}t_e ,
\end{align*}
where the last inequality uses \(n_e\le1+42t_e\) and
\(\alpha=42\beta\). Since \(\E_{\sigma}h_e=\alpha f_e\),
\begin{equation}\label{eq:zero}
  \E_{\sigma}\psi(h_e)
  \le 2-\alpha f_e-\beta\kappa+\frac{\alpha\kappa}{10}q_e
                   \qquad(e\in U).
\end{equation}

Now let \(e\in D\). We have \(h_e\ge(12-11)/53>0\).
If \(g_e\ge2\), then \(f_e\ge1\), so \(h_e\ge(24+42-11)/53>1\).
If \(g_e=1\), then \(|Z_e|\le n_e\le1+42t_e\). Since \(f_e-t_e=1-u_e-q_e\),
\[
    h_e\ge\frac{12+42f_e-1-42t_e}{53}
         =1-\alpha(u_e+q_e).
\]
Thus every choice of signs satisfies
\begin{equation}\label{eq:positive}
           \psi(h_e)=2(1-h_e)_+\le2\alpha(u_e+q_e)
                                \qquad(e\in D).
\end{equation}

We now average over \(g\). By~\eqref{eq:marginals}, the probabilities
of \(e\in U\) and \(e\in D\) are \(u_e\) and \(d_e\), respectively.
Combining~\eqref{eq:zero} and~\eqref{eq:positive} gives
\begin{align*}
 \E_{g,\sigma}\psi(h_e)
 &\le u_e\left(2-\alpha f_e-\beta\kappa+
                         \frac{\alpha\kappa}{10}q_e\right)
        +2\alpha d_e(u_e+q_e)\\
 &=(2-\beta\kappa)u_e+\alpha u_ed_e
        +\alpha\left(2d_e+\frac{\kappa}{10}u_e\right)q_e\\
 &\le (2-\beta\kappa)u_e+\alpha u_ed_e+2\alpha q_e .
\end{align*}
Here \(u_ef_e=u_ed_e\), \(u_e+d_e=1\), and \(\kappa/10\le2\).
Adding the linear term from~\eqref{eq:mean} and~\eqref{eq:psi} yields
\begin{equation}\label{eq:edge}
 \E_{g,\sigma}\Phi_e(h_e)
 \le (1+\beta)w_e^+f_e+(2-\beta\kappa)c_eu_e+
                  \alpha c_eu_ed_e+2\alpha c_eq_e .
\end{equation}
The same signs act on all edges, but summing~\eqref{eq:edge} requires
only linearity of expectation. By Lemma~\ref{lem:round}, the choice
of \(h^\star\), and~\eqref{eq:cost},
\begin{align*}
 C_3&\le\Phi(h^\star)\le\E_{g,\sigma}\Phi(h)\\
    &\le(1+\beta)(L-A-Q)+(2-\beta\kappa)A+\alpha H+2\alpha Q\\
    &=(1+\beta)L+(1-\omega)A+\alpha H+(2\alpha-1-\beta)Q .
    \qedhere
\end{align*}
\end{proof}

\section{The algorithm and its approximation guarantee}\label{sec:proof}

After the preprocessing in Section~\ref{sec:lp}, we apply
Algorithm~\ref{alg:wpp} with deterministic tie-breaking.
Each \(g\) requires one packing. We minimize the interpolated cost
over all pairs \((g,\sigma)\) before rounding the minimizer.

\begin{algorithm}[H]
\caption{Approximating the windy postman problem}\label{alg:wpp}
\small
\textbf{Input}\quad A connected loopless multigraph \(G=(V,E)\) with
\(E\ne\varnothing\) and directional costs \(w\).\\
\textbf{Output}\quad A postman tour of \(G\).
\begin{pseudocode}
\State \(T\gets\odd(E)\)
\State \((x^+,x^-,t)\gets\) an optimal rational solution of~\eqref{eq:lp} with \(x_e^\pm\le4m\) for all \(e\)
\State Reorient edges and relabel costs and variables so that \(x^+\ge x^-\)
\State \(f\gets x^+-x^-\), \quad \(\ell_e\gets c_e(1-\min\{1,f_e\}^2)\) for all \(e\in E\)
\State \(\suppG\gets\) support of a decomposition of \(f\) as in Lemma~\ref{lem:round}
\State \(g_1\gets\argmin_{g\in\suppG}\Phi(g)\), \quad \(W_1\gets\Tour(g_1)\)
\State \(J\gets\) a minimum-weight \(T\)-join in \((G,\ell)\)
\State \(W_2\gets\) an Euler tour of an integral optimum of~\eqref{eq:aug}
       with \(r=\ind+\ind_J\)
\State \(\xi\gets+\infty\)
\State \textbf{for each} \(g\in\suppG\) \textbf{do}
\State[1] \(U\gets\{e\in E:g_e=0\}\), \quad \(T_g\gets\odd(U)\)
\State[1] \(M_g\gets\) the multigraph with edge multiplicities~\eqref{eq:copies}
\State[1] \(\widehat J_1,\ldots,\widehat J_{11}\gets\) eleven edge-disjoint
          \(T_g\)-joins in \(M_g\) (empty if \(T_g=\varnothing\))
\State[1] \textbf{for} \(i=1,\ldots,11\) \textbf{do}
\State[2] \(J_i\gets\{e\in E:\widehat J_i\text{ contains an odd number of copies of }e\}\)
\State[2] \(z^i\gets\) the signed vector of an Eulerian orientation of \(U\triangle J_i\)
\State[1] \textbf{end for}
\State[1] \textbf{for each} \(\sigma\in\{-1,1\}^{11}\) \textbf{do}
\State[2] \(h\gets\bigl(12g+42f+\sum_{i=1}^{11}\sigma_i z^i\bigr)/53\)
\State[2] \textbf{if} \(\Phi(h)<\xi\) \textbf{then} \((\xi,h^\star)\gets(\Phi(h),h)\)
\State[1] \textbf{end for}
\State \textbf{end for}
\State \(W_3\gets\Tour(\Round(h^\star))\)
\State \textbf{return} \(\argmin_{W\in\{W_1,W_2,W_3\}}w(W)\)
\end{pseudocode}
\end{algorithm}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
By construction, \(W_1,W_2,W_3\) are feasible postman tours.
In~\eqref{eq:c1}, \eqref{eq:c2} and~\eqref{eq:c3}, the coefficients
of \(A\) are \(1,-1,1-\omega\), respectively. Weighting the bounds
by \(\omega,1,1\) eliminates \(A\) and gives
\begin{align*}
 (2+\omega)w(W)&\le\omega C_1+C_2+C_3\\
  &\le (3+\beta+\omega)L-(1-\alpha)H
                    -(2+\beta+\omega-2\alpha)Q .
\end{align*}
Substituting \(\alpha=42/53\), \(\beta=1/53\) and
\(\omega=443/6784\) yields
\begin{equation}\label{eq:strong}
         14011\,w(W)\le20923\,L-1408\,H-3387\,Q .
\end{equation}
As \(H,Q\ge0\), \eqref{eq:strong} gives the claimed bound even for \(L=0\). The strict improvement follows from
\[
 \frac32-\frac{3+\beta+\omega}{2+\omega}
 =\frac{\omega-2\beta}{2(2+\omega)}
 =\frac{(\kappa-1)\beta}{2(2+\omega)}>0 ,
\]
where the last inequality uses \(\kappa=\E|S_{10}|>1\).

We next bound the running time and the length of the output tour.
For both~\eqref{eq:lp} and~\eqref{eq:aug} with \(r_e\le2\), there
is an optimal solution with each directed traversal count at most
\(4m\). To see this, choose an optimum minimizing the total traversal
count. The arcs carrying more than two units of flow form an acyclic
digraph. Otherwise we could decrease flow around a directed cycle
until one arc carried exactly two units. Every affected edge would
still have total coverage at least two. Thus all coverage and odd-cut
constraints would remain satisfied. As the costs are nonnegative,
this contradicts our choice of optimum.

For any arc in this acyclic digraph, take a prefix of a topological
ordering that contains its tail and excludes its head. Each of the
at most \(2m\) arcs entering the prefix carries at most two units.
By balance, the flow on the chosen arc is at most \(4m\).
We may therefore impose these bounds when solving the two linear
programs. Minimum \(T\)-cut separation~\cite{PR} and the equivalence
of separation and optimization~\cite{GLS} give a polynomial-time
algorithm for~\eqref{eq:lp}. For~\eqref{eq:aug} we first compute a
bounded fractional optimum, then apply Lemma~\ref{lem:aug} without
the auxiliary upper bounds.

By Lemma~\ref{lem:round}, \(|\suppG|\le m+1\).
Each \(M_g\) has at most \(23m\) edges, and its packing can be found
in polynomial time by Appendix~\ref{app:pack}. The algorithm evaluates
at most \(2048(m+1)\) perturbations. Both bounded LPs have optimal basic solutions of polynomial encoding
length by Cramer's rule. Appendix~\ref{app:box} bounds the bit lengths in the
decomposition. The weights~\eqref{eq:ell} and perturbations~\eqref{eq:h}
then require only polynomially many bits. The bounds on the fractional solutions,
the rounding boxes and~\eqref{eq:h} ensure \(O(m)\) traversals per
edge. Hence the algorithm can write out the tour in polynomial time.
\end{proof}

Guan's reduction~\cite{Guan} transfers the guarantee to mixed
graphs if we choose a sufficiently large finite reverse cost.

\begin{corollary}\label{cor:mixed}
The mixed postman problem with nonnegative rational costs admits a
deterministic polynomial-time \(20923/14011\)-approximation.
\end{corollary}
\begin{proof}
A mixed postman tour covers every arc in its prescribed direction
and every edge in either direction at symmetric cost. If there are
no links, a trivial tour is optimal. Otherwise discard isolated vertices.
A tour exists exactly when replacing each undirected edge by two
opposite arcs gives a strongly connected digraph.

On a feasible instance, traverse the links in any order, choosing
an allowed direction for each. Join successive traversals, including
the last and first, by simple directed paths to obtain a tour. Its cost \(B_0\) has polynomial
encoding length. Keep the undirected edges and replace each arc by
a distinct windy edge with the original forward cost and reverse
cost \(2B_0+1\). Every mixed tour is a windy tour of the same cost.
Thus the tour returned by Algorithm~\ref{alg:wpp} has cost at most
\[
  \ratio\,\OPT_{\mathrm{mix}}\le \ratio B_0<2B_0+1 ,
\]
where \(\OPT_{\mathrm{mix}}\) is the optimum mixed tour cost.
No forbidden traversal occurs, so the tour is feasible for the
original instance.
\end{proof}

\section{An instance on four vertices}\label{sec:example}

The first two tours can both attain the bound \(3L/2\) even when
the relaxation is exact. Table~\ref{tab:example} gives such an instance
on \(V=\{a,b,c,d\}\). Each ordered pair denotes a distinct undirected
edge and specifies its reference direction. The costs and traversal
counts in each row apply to every edge in that row.

\begin{table}[ht]
\centering
\caption{A ten-edge instance and an optimal solution to~\eqref{eq:lp}.}
\label{tab:example}
\begin{tabular}{@{}clcc@{}}
\toprule
Group & Reference directions & \((w_e^+,w_e^-)\) & \((x_e^+,x_e^-)\)\\
\midrule
1 & \((a,b),(c,d)\)                 & \((1,1)\) & \((1/2,1/2)\)\\
2 & \((a,b),(b,a),(c,d),(d,c)\)     & \((0,3)\) & \((2,0)\)\\
3 & \((a,c),(b,d)\)                 & \((0,3)\) & \((1,0)\)\\
4 & \((c,b),(d,a)\)                 & \((1,3)\) & \((1,0)\)\\
\bottomrule
\end{tabular}
\end{table}

Every vertex has degree five. Hence \(T=V\), and each \(T\)-cut
has a singleton side. The solution in the table is balanced and has
\(t\)-value two on every such cut. Its cost is four, the sum of the
cheaper directional costs of all edges, so \(L=4\).

There is also a tour of cost four. Traverse the edges in groups 3
and 4 once each along the cycle \(a,c,b,d,a\). From \(a\) to \(b\),
traverse the two edges labeled \((a,b)\) once each. From \(b\) to
\(a\), traverse the edge labeled \((b,a)\) twice. Make the analogous choices between \(c\) and \(d\).
These traversals are balanced and give \(\OPT=4\).

The solution in the table has integral net flow, so \(\suppG=\{f\}\).
The first tour traverses each group 1 edge in both directions and
costs \(C_1=6\). For the second tour choose the group 3 edges as
\(J\). They form a \(T\)-join of zero \(\ell\)-weight. Both now
require at least two traversals. If all these traversals are forward,
at least four leave \(\{a,b\}\). The return crossings cost at least
four in total. If any group 3 edge is traversed backward, this costs
three and group 4 still costs at least two. In either case group 1
costs at least two, proving \(C_2\ge6\). Doubling the cycle
\(a,c,b,d,a\) in the optimal tour above gives \(C_2=6\).

For the third tour, let each \(\widehat J_i\) use a fresh copy of
each of the group 2 edges \((b,a)\) and \((d,c)\). Orient \(F_i\)
as two directed cycles of length two, with the group 1 edges forward.
Taking all signs positive gives net flow \(11/53\) in group 1,
\(108/53\) on \((a,b),(c,d)\) in group 2, \(119/53\) on the other
two group 2 edges, and \(54/53\) in groups 3 and 4. This choice
maximizes \(|h_e|\) on both group 1 edges. All other edge costs are
independent of the signs, so the choice minimizes \(\Phi(h)\).
The four values can be rounded to \(1,2,3,1\), respectively, within
the rounding box. This gives a circulation of cost four, so
\(C_3=4\) for these choices. Other minimum-weight joins can make
\(W_2\) cheaper.

\section{Concluding remarks}\label{sec:end}

The odd-cut constraints control two different parity corrections.
They bound the weight of a join on the original odd-degree vertices
and guarantee a packing of joins on the odd-degree vertices of the
edges rounded to zero. The second use yields the improvement over
\(3/2\) for the same relaxation.

What is the integrality gap of~\eqref{eq:lp}? In
Section~\ref{sec:example}, \eqref{eq:half} is tight even though
the LP optimum equals the tour optimum. A related question is whether
choosing the Eulerian orientations jointly can improve the guarantee.
The estimate in~\eqref{eq:edge} uses only the number of even subgraphs
containing each edge and ignores how these subgraphs intersect.

\section*{Acknowledgments}
The author thanks Matt DeVos and Paul Seymour for making their
manuscript on packing \(T\)-joins~\cite{DS} publicly available.

\section*{AI assistance and provenance}
The author posed the question of improving the \(3/2\) guarantee for
the windy postman problem and directed the research. The author
reviewed the argument as a whole, found no errors, and takes
responsibility for the manuscript. OpenAI's ChatGPT contributed
substantially to the rounding constructions and their analysis.
It also wrote and ran computational checks on small instances and
on inequalities in the proof, drafted and edited the manuscript,
checked references, and helped develop the Lean formalization.
The running-time analysis in Section~\ref{sec:proof} and the
appendices is outside the scope of the formalization.
We formally verified tour feasibility and the LP-relative cost
bound in Theorem~\ref{thm:main} using Lean~4 and made the proofs
available at \mbox{\url{https://github.com/Angelic890/wpp-lean}}
(\href{https://github.com/Angelic890/wpp-lean/tree/a700ae0b4f3bdaa8c52432ea74e9d5bed590267b}{commit \texttt{a700ae0}}).

\appendix
\section{Decomposing a circulation in a unit box}\label{app:box}

We give the decomposition algorithm used in Lemma~\ref{lem:round}.
Set \(l=\floor y\) and \(p=\ceil y\). Maintain a remaining weight
\(\lambda\) and a vector \(v\) such that \(v/\lambda\in P(y)\)
whenever \(\lambda>0\). Initially \((\lambda,v)=(1,y)\).

While \(\lambda>0\), fix the coordinates of \(v/\lambda\) that are
at a bound and choose an integral vertex \(g\) of the resulting face
of \(P(y)\). Such a vertex can be found by minimizing the coordinates
successively, fixing each at its minimum before proceeding to the
next. Let \(\eta\) be the largest number in \([0,\lambda]\) satisfying
\[
             (\lambda-\eta)l\le v-\eta g\le(\lambda-\eta)p .
\]
Assign weight \(\eta\) to \(g\) and replace \((\lambda,v)\) by
\((\lambda-\eta,v-\eta g)\). The balance equations and all previously
tight bounds are preserved. Every other coordinate was strictly
between its bounds, so \(\eta>0\). By maximality of \(\eta\),
either the remaining weight vanishes or a new coordinate becomes
tight. At termination \(v=0\), and the chosen vertices and weights
give the desired convex decomposition with at most \(m+1\) terms.

To bound the encoding length, write the inequalities defining
\(\eta\) as
\[
 \eta(g_e-l_e)\le v_e-\lambda l_e,\qquad
 \eta(p_e-g_e)\le\lambda p_e-v_e .
\]
Since \(p_e-l_e\le1\) and \(g_e\) is integral, every nonzero
coefficient of \(\eta\) is one. Thus a common denominator of the entries of \(y\) suffices
for all weights and all successive vectors \(v\). The product of the
input denominators has polynomial bit length, and
\(|v_e|\le\max\{|l_e|,|p_e|\}\). This establishes the claimed
polynomial running time.

\section{Constructing the packing of joins}\label{app:pack}

We describe a polynomial-time implementation of
Theorem~\ref{thm:packing} for fixed \(k\), following the contraction argument of
DeVos and Seymour~\cite[Section~2]{DS}. Let \(M\) be a multigraph
with \(S=\odd(E(M))\), and call the vertices of \(S\) terminals.
Every \(S\)-cut has odd size, so a lower bound of \(2k\) on these
cuts implies a lower bound of \(2k+1\).

Delete loops and isolated vertices. If \(S=\varnothing\), return
\(k\) empty joins. We may work componentwise, since each component
contains an even number of terminals. For each \(i\), take the union
of the \(i\)-th joins over the components.

\subsection{Splitting off pairs of edges}

Let \(v\notin S\) have positive degree. To split off two distinct
edge copies \(vx,vy\), delete them and add \(xy\), discarding the
loop if \(x=y\). The odd-degree set is unchanged. For any
\(X\subseteq V(M)\setminus\{v\}\), the cut size decreases by two
if \(x,y\in X\) and stays unchanged otherwise. Every \(S\)-cut
has a side avoiding \(v\). Call such a side \emph{tight} if its cut
has size \(2k+1\). A split preserves the cut bound exactly when
no tight set contains both \(x\) and \(y\).

Suppose two distinct inclusion-maximal tight sets \(X,Y\) contain
a common neighbor of \(v\). If \(|X\cap Y\cap S|\) is odd, the
intersection and union both define \(S\)-cuts. Submodularity of
the cut function then forces \(X\cup Y\) to be tight, contradicting
maximality. Otherwise \(X\setminus Y\) and \(Y\setminus X\) both
define \(S\)-cuts. For disjoint sets \(P,Q\), let \(E_M(P,Q)\)
denote the edges between them. The identity
\begin{align*}
 |\delta(X)|+|\delta(Y)|
   &=|\delta(X\setminus Y)|+|\delta(Y\setminus X)|\\
   &\quad+2|E_M(X\cap Y,V(M)\setminus(X\cup Y))|
\end{align*}
also gives a contradiction. The two cuts on the right have size at least \(2k+1\)
each, and the common neighbor contributes two more.

Thus each neighbor of \(v\) belongs to at most one maximal tight
set. No tight set contains all neighbors, since adding \(v\) would
preserve terminal parity and strictly decrease the cut size.
Choose an incident edge \(vx\). If no tight set contains \(x\),
any other incident edge will do. Otherwise take \(vy\) with \(y\)
outside the unique maximal tight set containing \(x\). This proves
that a suitable pair exists even in the presence of parallel edges.

One can find a pair by testing the minimum \(S\)-cut after each
tentative split~\cite{PR}. Continue until all remaining vertices
are terminals, discarding isolated vertices as they arise. Once we
have found the joins in the resulting graph, undo the splits in
reverse order. Replacing each selected new edge by its original pair
preserves both degree parities and edge-disjointness.

\subsection{Tree packing and contraction}

The Nash-Williams--Tutte theorem~\cite{NW,Tutte} states that a
multigraph contains \(k\) edge-disjoint spanning trees if and only
if every partition into \(p\) nonempty parts has at least \(k(p-1)\)
edges between parts. Matroid union finds such a packing in polynomial
time~\cite[Chapter~51]{Schrijver}. In a rooted tree, a join for any
even set of vertices is obtained by taking a parent edge whenever
the subtree below it contains an odd number of vertices of that set.

If the remaining graph is \(2k\)-edge-connected, every partition into
\(p\ge2\) parts has at least \(kp\) edges between parts, by summing
the cut sizes of the parts. We may therefore take an \(S\)-join
from each of \(k\) edge-disjoint spanning trees.

Otherwise choose an inclusion-minimal nonempty proper set \(X\)
with \(|\delta(X)|<2k\). To find one, start with a side of a minimum
cut. For each ordered pair \(s,t\) of distinct vertices in the current
side, contract its complement together with \(t\) to a sink and find
a minimum cut separating \(s\) from this sink. If its value is below
\(2k\), replace the current side by the smaller side containing \(s\)
and repeat. Every nonempty proper subset of the current side contains
some \(s\) and excludes some \(t\), so the procedure finds a minimal
set in polynomial time.

All remaining vertices are terminals. Hence singleton cuts have
size at least \(2k+1\), so \(|X|\ge2\), and \(|X\cap S|\) is even
because \(|\delta(X)|<2k\). For any partition of \(X\) into \(p\ge2\)
nonempty parts, each part has cut size at least \(2k\) in \(M\)
by minimality. The number of edges of \(M[X]\) between parts is
therefore at least
\[
                \frac{2kp-|\delta(X)|}{2}\ge k(p-1).
\]
Reserve \(k\) edge-disjoint spanning trees in \(M[X]\), contract
\(X\) to a vertex and delete loops. The new vertex is a nonterminal.
Every cut with an odd number of terminals on one side lifts to an
\(S\)-cut of the same size in \(M\). We can thus apply the construction
recursively.

Expand the contracted vertex and restore the original endpoints
of all crossing edges. Each returned join had even degree at that
vertex. Since \(|X\cap S|\) is even, an even number of vertices
of \(X\) now have the wrong degree parity in that join. Correct
these parities using a different reserved tree for each join.
The joins remain edge-disjoint. Each split or contraction decreases
\(|V(M)|+|E(M)|\) by at least one and takes polynomial time.

\section{Choosing the number of joins}\label{app:choice}

Consider the same construction with \(k=2j+1\) joins, where
\(j\ge1\) is a fixed integer. In~\eqref{eq:copies}
replace the first multiplicity by
\(\min\{2k+1,1+2\floor{(2k-1)t_e}\}\) and the other two by
\(2k\) and \(2k+1\), respectively. The parity argument in
Lemma~\ref{lem:copies} still applies. If no edge of a \(T_g\)-cut
has multiplicity at least \(2k\), then~\eqref{eq:lp} guarantees
more than \(2k-1\) copies on that cut. We obtain \(k\) joins with
\(n_e\le1+(4k-2)t_e\) whenever \(g_e\le1\).

Set \(Z=\sum_{i=1}^k\sigma_i z^i\) and
\[
 h=\frac{(k+1)g+(4k-2)f+Z}{5k-2},\qquad
 \beta_k=\frac1{5k-2},\qquad \alpha_k=(4k-2)\beta_k .
\]
For \(e\in U\), \(|h_e|\le1\). The proof of Lemma~\ref{lem:signs}
gives \(\E|S_r|\ge rK_j/(k-1)\) for \(0\le r\le k\), where
\[
                   K_j=\E|S_{2j}|=2j\,4^{-j}\binom{2j}{j}.
\]
Thus \(\E_{\sigma}|h_e|\ge\beta_k K_j-\alpha_k K_j t_e/(k-1)\)
on \(U\). For \(g_e=1\), we have \(h_e\ge\beta_k>0\) and
\(h_e\ge1-\alpha_k(u_e+q_e)\). For \(g_e\ge2\),
\(h_e\ge5k/(5k-2)>1\).
Since \(K_j/(k-1)\le1\), the proof of Proposition~\ref{prop:third}
gives~\eqref{eq:c3} with \(\alpha_k,\beta_k\) and
\(\omega_k=(1+K_j)\beta_k\) in place of \(\alpha,\beta,\omega\).
The coefficients of \(H\) and \(Q\) in the weighted sum remain
nonpositive since \(\alpha_k<1\).

The improvement over \(3/2\) is consequently
\[
       \Delta_j=\frac{(K_j-1)\beta_k}{2(2+\omega_k)}
                =\frac{K_j-1}{2(20j+7+K_j)} .
\]
Substituting \(K_{j+1}=(1+1/(2j))K_j\) and cross-multiplying gives
\[
      \Delta_{j+1}>\Delta_j
      \quad\Longleftrightarrow\quad (10-4/j)K_j<20 .
\]
The product \((10-4/j)K_j\) is strictly increasing in \(j\).
Since \(K_4=35/16\) and \(K_5=315/128\), it is below \(20\)
at \(j=4\) and above \(20\) at \(j=5\). The largest improvement
in this family therefore occurs at \(j=5\), or \(k=11\).

\clearpage
\phantomsection
\pdfbookmark[1]{References}{references}

\end{document}